\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1.2in]{geometry}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{url}
\usepackage{microtype}
\usepackage{listings}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Blocking sets inside random subsets of projective planes and designs},pdfauthor={David Rundus}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\cL}{\mathcal L}
\newcommand{\cP}{\mathcal P}

\newcommand{\RepoURL}{https://github.com/rundvd/random-blocking-sets}

\begin{document}

\title[Blocking sets inside random subsets of projective planes]{Blocking sets inside random subsets of projective planes and designs}

\author{David Rundus}
\address{Baylor University, Waco, Texas, USA}
\email{David\_Rundus1@baylor.edu}
\thanks{The mathematics and the text of this paper were produced by a system of AI agents that the author designed and oversaw. The section ``How this paper was produced'', before the references, describes how, and what has been checked.}


\begin{abstract}
Let $R$ be a random subset of the points of a projective plane of order $q$, in which each point is included independently with a fixed probability $\rho\in(0,1)$, and let $\beta(R)$ be the least size of a subset of $R$ that meets every line. For $\rho=1/2$, Alon conjectured that with high probability $\beta(R)\ge f(q)\,q$ for some function $f(q)\to\infty$, and suggested that even $\beta(R)=\Omega(q\log q)$ may hold. We prove the first statement: for every fixed $\rho$ there is $c>0$ such that, in every projective plane of large order $q$, we have $\beta(R)\ge c\,q\log q/\log\log q$ with probability $1-e^{-\Omega(q)}$. This is sharp up to a factor of order $\log\log q$. We also prove a version for regular hypergraphs with small codegrees and not too many vertices, which covers $2$-designs whose blocks are not too large. The idea is that if $R$ contained a smaller blocking set, then a short message, consisting of a sparse random sample of that set and a list of integers, would let a random procedure find, with probability at least $e^{-o(q)}$, a set of at least $q/16$ points in which $R$ is unusually dense. A union bound over all such messages shows that this is unlikely. All numbered results have been verified in Lean~4, and the formal proof of the two main theorems follows the one given here.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Blocking sets inside a random set}\label{sec:results}

Consider a projective plane of order $q$ with point set $\cP$ and line set $\cL$, so that $|\cP|=|\cL|=N:=q^2+q+1$. We call a set of points that meets every line a \emph{blocking set}, even if it contains a line. The smallest blocking sets are the lines themselves, with $q+1$ points. Suppose now that we may only use the points of a random set $R\subseteq\cP$, which contains each point independently with probability $\rho\in(0,1)$. Let $\beta(R)$ be the least size of a blocking set $B\subseteq R$, with $\beta(R)=\infty$ if some line misses $R$. For fixed $\rho$ and large $q$, it is very likely that $R$ contains no line and that every line meets $R$, so that $\beta(R)$ is finite. How much larger than $q$ must $\beta(R)$ be?

Alon \cite{A24,A25,A26} conjectured that, for $\rho=1/2$ and $q$ a prime power, with high probability $\beta(R)\ge f(q)\,q$ for some function $f(q)\to\infty$, and suggested that this may even be true with $f(q)=\Omega(\log q)$. The conjecture was proposed as a route to a negative answer to a question of Erd\H{o}s \cite{E81}: if every block of a pairwise balanced design on $n$ points has more than $c_1\sqrt n$ points, is there always a set of points that meets every block in at least one and at most $c_2$ points, where $c_2$ depends only on $c_1$? Nie \cite{N26} has since shown that the answer is negative, by proving that with high probability every subset of $R$ that meets every line has many points on some line, and records Alon's conjecture as open \cite[Conjecture~4.2]{N26}. We prove the first part of the conjecture, in every projective plane of large order and for every fixed $\rho$.

Throughout, $\log$ denotes the natural logarithm, and \emph{with high probability} means with probability tending to $1$ as $q\to\infty$ (or as $Q\to\infty$, for the block systems of Section~\ref{sec:systems}). Asymptotic notation refers to the same limit, and subscripts on $O$, $\Omega$ and $\Theta$ show what the constants depend on.

\begin{theorem}\label{thm:plane}
For every $\rho\in(0,1)$ there are $c>0$ and $q_0$ such that for every projective plane of order $q\ge q_0$,
\[
\Pr\Bigl[\beta(R)<c\,\frac{q\log q}{\log\log q}\Bigr]\le\exp\bigl(-(1-\rho)q/300\bigr).
\]
\end{theorem}

Thus $\beta(R)=\Omega_\rho(q\log q/\log\log q)$ with probability $1-e^{-\Omega_\rho(q)}$. Since $R$ contains no line with high probability, the earlier lower bounds that we know of come from results on blocking sets that contain no line. Bruen \cite{Bru71} proved that such a set has at least $q+\sqrt q+1$ points in every projective plane, and Blokhuis \cite{Blo94} proved that it has at least $3(q+1)/2$ points in $\mathrm{PG}(2,q)$ if $q$ is prime.

An upper bound of $(1+o(1))\,q\log q$ follows from a random choice: keep each point of $R$ independently with probability $\log q/(\rho q)$, and add one point of $R$ on each line that is still missed; the expected number of these lines is $O(q)$. The following construction improves the constant from $1$ to $\rho/(-\log(1-\rho))<1$: take a suitable number of lines through one point, about $\log q/(-\log(1-\rho))$, keep their points in $R$, and add one point of $R$ on each line that is still missed.

\begin{proposition}\label{prop:upper}
Let $\rho\in(0,1)$, let $\omega\colon\mathbb N\to\mathbb R$ satisfy $\omega(q)\to\infty$, and let $\varepsilon>0$. There is $q_0$ such that for every projective plane of order $q\ge q_0$, with probability at least $1-\varepsilon$ some $B\subseteq R$ meets every line and has $|B|\le(\rho/\theta)\,q\log q+\omega(q)\,q$, where $\theta=-\log(1-\rho)$.
\end{proposition}

For $\rho=1/2$ the leading constant $\rho/\theta$ is $1/(2\log 2)\approx0.721$. Together, the two results determine $\beta(R)$ up to a factor $O_\rho(\log\log q)$. Whether $\beta(R)$ has order $q\log q$, as Alon suggested, remains open.

Theorem~\ref{thm:plane} also has the consequence for which the conjecture was proposed. It implies a version of Nie's theorem, with a smaller constant.

\begin{corollary}\label{cor:nie}
For every $\rho\in(0,1)$ there are $c'>0$ and $q_0$ such that for every projective plane of order $q\ge q_0$, with probability at least $1-\exp(-(1-\rho)q/300)$ every $B\subseteq R$ that meets every line has at least $c'\log q/\log\log q$ points on some line.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:plane}, with at least the stated probability every such $B$ has $|B|\ge c\,q\log q/\log\log q$. Since $\sum_\ell|B\cap\ell|=(q+1)|B|$ and $N\le(q+1)^2$, some line contains at least $|B|/(q+1)\ge(c/2)\log q/\log\log q$ points of $B$.
\end{proof}

Nie's proof, which is different (Section~\ref{sec:related}), extends to every projective plane and every fixed $\rho$ and gives the much larger constant $c'=1/40$, but a weaker bound on the failure probability: $\exp(-\Theta(q\log\log q/\log q))$ for $\rho=1/2$, rather than $\exp(-\Omega(q))$.

In the other direction, Erd\H{o}s, Silverman and Stein \cite{ESS83} showed by a random choice of points that every projective plane of large order $q$ has a set of points that meets every line in at least one and at most $O(\log q)$ points. For subsets of $R$ the same holds with high probability: every line then has between $\rho q/2$ and $2\rho q$ points of $R$, and \cite[Proposition~3.1]{A24}, applied to the sets $\ell\cap R$, gives a subset of $R$ that meets every line in at least one and at most $O_\rho(\log q)$ points. It has $O_\rho(q\log q)$ points in all, since the $q+1$ lines through a fixed point cover the plane. Nie \cite[Section~4]{N26} makes the same observation for every block design on $n$ points whose blocks have order $\sqrt n$ points. So the bound in Corollary~\ref{cor:nie} is also sharp up to a factor $O_\rho(\log\log q)$.

\subsection{Block systems}\label{sec:systems}

The proof uses only a few properties of projective planes, and we state the main theorem for the systems that have them. A \emph{block system} consists of a finite nonempty set $X$ of points and a finite set $\Lambda$ of blocks with an incidence relation $x\in F$. Blocks may be empty, and two blocks may have the same points. We assume that every point lies in exactly $d\ge1$ blocks, so that a block system is a $d$-regular hypergraph in which edges may be empty or repeated, and write
\[
M=|\Lambda|,\qquad Q=M/d .
\]
In a projective plane of order $q$, with the lines as blocks, $d=q+1$ and $Q=q+1/(q+1)$. In general, a set of points that meets every block has at least $Q$ points, so $Q$ plays the role of $q$. Let $H\ge2$ be an integer. We make two assumptions:
\begin{itemize}[leftmargin=3.2em]
\item[(S)] $|X|\le Q^H$;
\item[(P)] any two distinct points lie in at most $Hd/Q$ common blocks.
\end{itemize}
In the language of hypergraphs, (P) is a bound on the codegrees. A projective plane satisfies both conditions with $H=3$ (Lemma~\ref{lem:design}). In the proof, (S) is used only to bound $|X|$ in Section~\ref{sec:count}, and (P) only to bound the number of blocks that contain two given points, in \eqref{eq:load} and Lemma~\ref{lem:est}. The set $R\subseteq X$ contains each point independently with probability $\rho$. A set $B\subseteq X$ \emph{misses} a block $F$ if no point of $B$ lies in $F$.

\begin{theorem}\label{thm:main}
For every $\rho\in(0,1)$ there is $c>0$, and for every integer $H\ge2$ there is $Q_0=Q_0(H,\rho)$, such that for every block system satisfying \textup{(S)} and \textup{(P)} with $Q\ge Q_0$, the probability that some $B\subseteq R$ with $|B|\le c\,Q\log Q/\log\log Q$ misses at most $Q^{-1/(250\log\log Q)}M$ blocks is at most $\exp(-(1-\rho)Q/300)$.
\end{theorem}

So with high probability every subset of $R$ of at most this size misses more than a $Q^{-1/(250\log\log Q)}=Q^{-o(1)}$ fraction of the blocks. For Theorem~\ref{thm:plane} we only need that each of them misses at least one block.

Hypothesis (P) holds for every $2$-design, and (S) holds when the blocks are not too large.

\begin{corollary}\label{cor:design}
Let $\rho\in(0,1)$ and let $H\ge2$ be an integer. For every $2$-$(v,k,\lambda)$ design with $\lambda\ge1$, $2\le k<v$ and $v\le(v/k)^H$, with $Q=v/k\ge Q_0(H,\rho)$, the conclusion of Theorem~\ref{thm:main} holds.
\end{corollary}

The condition $v\le(v/k)^H$ says that $k\le v^{1-1/H}$. For example, it holds with $H=n+1$ for the points and hyperplanes of $\mathrm{PG}(n,q)$ with $n\ge2$, and with $H=2$ for affine planes.

For each fixed $\rho$, the failure probability in Theorems~\ref{thm:plane} and~\ref{thm:main} is optimal up to the constant in the exponent: in a projective plane, $R$ contains a given line with probability $\rho^{q+1}$, and a line meets every line. The proof gives $c=(1-\rho)/(3\cdot10^6)$ in both theorems. We have made no attempt to optimize the constants, and $Q_0$ and $q_0$ are very large: for $\rho=1/2$ the estimate in the proof of Lemma~\ref{lem:floor} needs $\log Q$ to be larger than $7\cdot10^7$.

\subsection{The idea of the proof}\label{sec:idea}

The difficulty is that there are too many possible small blocking sets $B$ for a union bound: each of them lies in $R$ with probability $\rho^{|B|}$, but in a plane of order $q$ there are $e^{\Omega(b\log q)}$ blocking sets of each size $b$ between $2q$ and $q\log q$, for example the sets that consist of a line and further points. The standard remedy is the container method \cite{BMS15,ST15}. Its most direct use, which covers all small blocking sets by containers and takes a union bound over the containers, fails: a given line lies in $R$ with probability $\rho^{q+1}$, but for every constant $K$ and large $q$ it takes more than $e^{Kq}$ containers of $o(q^2)$ points to cover the sets of at most $2q$ points that contain this line, so the union bound over the containers is useless. Section~\ref{sec:containers} shows that in some planes this remains so after one excludes the unlikely sets $R$ that contain an unusually large fraction of the points of a line, and discusses the containers used by Nie \cite{N26}.

Like the container method, our argument takes a union bound over small parts of $B$. But a small part only has to lead to a set in which $R$ is unusually dense, and this set need not contain $B$, so the count of containers above does not apply to it. Suppose that $R$ contains a set $B$ of at most $c\,q\log q/\log\log q$ points that meets every line, and take a random sample that contains each point of $B$ independently with probability $(\log q)^{-2}$. A typical sample can be described by $o(q)$ bits. Together with $o(q)$ further bits, which record how many points the procedure below puts into $W$ in each of its rounds, it forms a message. We show that a random procedure that is given this message, but does not know $R$, finds a set $W$ of at least $q/16$ points of which fewer than a $(1-\rho)/2$ fraction lie outside $B$, with probability at least $e^{-o(q)}$ over its own random choices. Since $B\subseteq R$, fewer than a $(1-\rho)/2$ fraction lie outside $R$, which is less than half of what one expects for a fixed set $W$.

On the other hand, if the message is fixed and $R$ is random, then by the Chernoff bound the procedure finds a set of this size with so few points outside $R$ only with probability $e^{-\Omega_\rho(q)}$, over $R$ and its own choices together. By Markov's inequality, for a fixed message, the sets $R$ for which the procedure finds such a set with probability at least $e^{-o(q)}$ over its own choices have probability $e^{-\Omega_\rho(q)}$. If $R$ contains a set $B$ as above, then $R$ is of this kind for some message, and a union bound over the $e^{o(q)}$ possible messages shows that this is unlikely.

To recognize points of $B$, we use that on a line with $n$ points of $B$, each of these has only $n-1$ points of $B$ besides itself, while a point of the line outside $B$ has $n$. We give each point a score that magnifies this difference, and the procedure builds $W$ from points with high estimated scores. This is where we use that $B$ meets every line. On a line that missed $B$, every point would see no other point of $B$, and the same is true of the only point of $B$ on a line that meets $B$ once, so the count could not tell them apart. The scores have to be estimated from the sample, and this limits the size of the sets $B$ that we can treat. This is the only place where a factor of order $\log\log q$ is lost. Section~\ref{sec:loss} shows that this loss is unavoidable with this encoding and this way of comparing scores, if the scores are of the kind described in Section~\ref{sec:o-score}, are normalized as in Section~\ref{sec:score} and have unbiased estimators bounded by a fixed power of $q$.

\subsection{Related work}\label{sec:related}

Alon stated the conjecture as Conjecture~3.2 of \cite{A24}, Conjecture~5 of \cite{A25} and Conjecture~4.7 of \cite{A26}. In \cite{A24} Alon noted that related results had been proved with the container method \cite{BSol18,BS20}, for very different parameters. The note also contains a proof of a lower bound of order $q\log q$ in a model where each line is thinned independently \cite[Claim~2.2]{A24}; there a fixed set of points faces independent events for different lines, and a union bound over all sets suffices.

Nie \cite[Theorem~1.2]{N26} proves that for infinitely many $n$ there are block designs on $n$ points, with all blocks larger than $0.6\sqrt n$, in which every transversal, that is, every set that meets all blocks, meets some block in at least $\log n/(100\log\log n)$ points. The design is the set $R$ itself, for $\mathrm{PG}(2,q)$ and $\rho=1/2$, with the sets $\ell\cap R$ as blocks, and the proof combines hypergraph containers for sets with few points on every line with Janson's inequality. The proof is written for this case. However, its estimate for transversals uses the plane only through incidence counts that hold in every projective plane, and $\rho$ enters only in the proof of \cite[Lemma~3.3]{N26}, where the powers of $1/2$ become powers of $1-\rho$ and the constant in the final exponent then depends on $\rho$. For Nie's parameter $k=\lceil\log q/(40\log\log q)\rceil$ these powers are $q^{-o(1)}$, so the estimate extends to every projective plane and every fixed $\rho$. With high probability it gives the lower bound of Corollary~\ref{cor:nie} with $c'=1/40$. For $\rho=1/2$ this implies the bound of \cite[Theorem~1.2]{N26} in terms of $n$, and the failure probability is at most $\exp(-q/(100k))$ \cite[Section~3.3]{N26}. Nie conjectures that $c\log n$ is possible \cite[Conjecture~4.1]{N26} and observes that $\beta(R)=\Omega(q\log q)$ would imply this.

In several closely related problems the sets to be met are random and the points used to meet them are not restricted. Kahn \cite{K92} showed that for a suitable constant $A$ and $m\ge Aq\log q$ random lines, with high probability no set of fewer than $q+1$ points meets them all, and Alon, Bollob\'as, Kim and Vu \cite{ABKV03} use the dual form of this result, on covering a random point set by lines. There the minimum stays at its deterministic value $q+1$. Lower bounds for $\varepsilon$-nets for lines in the plane were proved by Alon \cite{A12}, by Balogh and Solymosi \cite{BSol18} and by Balogh and Samotij \cite{BS20}, and Hoshen and Samotij \cite{HS26} recently found the optimal order. They also study sets inside a random vertex set of a linear hypergraph that meet every edge containing many points of the random set, but their proof relies on edges that miss the random set entirely \cite[Lemma~3.1]{HS26}. In a projective plane with $\rho$ fixed, with high probability there are none.

Recovering information about an unknown set from a small subset of it, or of its neighborhood, is a standard device in the container method; see Galvin's exposition \cite{G19} of Sapozhenko's graph containers and the recent container lemma of Campos and Cheng \cite{CC26}. Our proof also uses two known tools. Given a sample of a set $S$, we estimate a function of $|S\cap F|$ from the number of sampled points in a block $F$ by an unbiased estimator, in the spirit of the Good--Toulmin estimator for the number of new species in a further sample \cite{GT56,OSW16}. We choose points with high estimated scores by the exponential mechanism of McSherry and Talwar \cite{MT07}, which comes from differential privacy. It is well known in adaptive data analysis that estimates from one sample can fail when the questions depend on the sample \cite{DFH15}; Section~\ref{sec:o-reuse} explains how we avoid this.

\subsection{Organization and formalization}\label{sec:org}

Section~\ref{sec:outline} outlines the proof of Theorem~\ref{thm:main}. Section~\ref{sec:setting} fixes notation, deduces Theorem~\ref{thm:plane} and Corollary~\ref{cor:design} from Theorem~\ref{thm:main}, and proves Proposition~\ref{prop:upper}. Sections~\ref{sec:score} to~\ref{sec:count} prove Theorem~\ref{thm:main}: we construct the score (Section~\ref{sec:score}), analyze a process that knows the hypothetical small set (Section~\ref{sec:ref}), and imitate this process from a short message (Section~\ref{sec:count}). Section~\ref{sec:limits} discusses the limits of the method and open problems.

All numbered results have been verified in Lean~4 \cite{MU21} with Mathlib \cite{Mat20}. The formal proof of Theorem~\ref{thm:main} follows Sections~\ref{sec:score} to~\ref{sec:count} lemma by lemma and yields Theorem~\ref{thm:plane} as in Section~\ref{sec:setting}. Both use $c=(1-\rho)/(3\cdot10^6)$. Appendix~\ref{app:lean} gives the details. The section ``How this paper was produced'', before the references, describes the use of AI systems and what has been checked.

\section{Outline of the proof}\label{sec:outline}

This section is informal. Let $C\ge1$, where in the end $C$ will have order $\log Q/\log\log Q$, and suppose that $R$ contains a set $S$ with $|S|\le CQ$ that misses few blocks. For concreteness the reader may think of a projective plane, where $Q\approx q$, and of a set $S$ that meets every line, like the set $B$ in Section~\ref{sec:idea}.

\subsection{What to count}\label{sec:o-count}

A union bound over all sets of at most $CQ$ points fails, as explained in Section~\ref{sec:idea}. We look instead for a set $W$ with at least $Q/16$ points of which fewer than $\alpha|W|$ lie outside $R$, where $\alpha=(1-\rho)/2$. For a fixed set $W$, the expected number of its points outside $R$ is $2\alpha|W|$, so by the Chernoff bound a fixed $W$ has this property with probability at most $e^{-\Omega_\rho(Q)}$. It therefore suffices to show that, whenever $S$ exists, such a set $W$ is found with probability at least $e^{-o(Q)}$ by a random procedure that does not use $R$ and knows nothing about $S$ except a message of $o(Q)$ bits. The set $W$ need not contain $S$, and it need not be contained in $S$.

\subsection{Recognizing points of \texorpdfstring{$S$}{S}}\label{sec:o-score}

Write $n(F)=|S\cap F|$ for a block $F$. If $x\notin S$, then a block $F$ through $x$ contains $n(F)$ points of $S$ other than $x$, but if $x\in S$, then it contains only $n(F)-1$. We turn this difference into a score. For a positive function $f$, let $v(x)$ be the average of $f(|(S\setminus\{x\})\cap F|)$ over the blocks $F$ through $x$. Let $\E$ denote the average over all blocks. For every set $U$ of points disjoint from $S$, double counting gives
\begin{equation}\label{eq:o-totals}
\sum_{x\in S}v(x)=Q\,\E\bigl[n f(n-1)\bigr]\qquad\text{and}\qquad
\sum_{x\in U}v(x)=Q\,\E\bigl[k f(n)\bigr],
\end{equation}
where $k(F)=|U\cap F|$, and where blocks with $n=0$ contribute nothing to the first average. Suppose that $f$ has \emph{gain} $\kappa$, by which we mean
\[
n f(n-1)\ge\kappa f(n)\qquad\text{for all }n\ge1 .
\]
So if $n<\kappa$, then a block with $n$ points of $S$ contributes more to the score of each of these points than to that of any other point in it.

If the blocks missed by $S$ contribute little to $\E f(n)$, then the points of $S$ have total score at least about $\kappa Q\,\E f(n)$. Now list slightly more than $CQ$ points with the highest scores, in decreasing order (or all remaining points, if fewer remain, as in Section~\ref{sec:ref}). The list has at least as many points as $S$, so its total score is at least that of $S$.

The listed points outside $S$ can hold only a small part of this total if they are spread evenly. Indeed, a random block contains a given point with probability $1/Q$, so on average it contains at most about $C$ listed points, and if every block contained at most $2C$ of them, then by \eqref{eq:o-totals} the total score of those outside $S$ would be at most $2CQ\,\E f(n)$. This is a small fraction of the total if $\kappa$ is a large multiple of $C$. But if at least an $\alpha$ fraction of every initial segment of the list were outside $S$, then, since the scores decrease along the list, the points outside $S$ would hold at least an $\alpha$ fraction of the total score. So some initial segment has fewer than an $\alpha$ fraction of its points outside $S$.

We remove the longest such segment, put its points into $W$, and repeat this for a number of rounds that is fixed in advance. We also discard the blocks that meet the segment, so that a remaining block still has all of its points of $S$ and the scores can be compared again in the next round. The task is to show that $W$ then has at least $Q/16$ points.

\subsection{Crowded blocks}\label{sec:o-weights}

The list need not be spread evenly. A few blocks that contain many listed points may carry most of $\E[kf(n)]$, and then there may be no segment to remove. We therefore give each block a weight $w(F)\in[0,1]$, initially $1$, and use $w(F)f(\cdot)$ in place of $f(\cdot)$ in the score. We follow the \emph{potential} $V=\E[wf(n)]$, the average weighted value of $f$ over the blocks. After each round we multiply the weight of every block that contains $k$ points of the current list by $e^{-k/b}$, where $b$ is a small power of $Q$. Suppose that fewer than $Q/16$ points are removed in all rounds together. After the initial segment has been removed, the argument above shows that the rest of the list must crowd the blocks that carry much of the potential, so each round lowers $\log V$ by at least a constant times $\kappa/b$. On the other hand, an average block contains only about $C$ listed points, and most blocks contain no removed point. Jensen's inequality therefore shows that after $i$ rounds $\log V$ is still at least about $-iC/b$, up to an additive term of order $\kappa$. If $\kappa$ is a large multiple of $C$, the two bounds contradict each other after a suitable number of rounds, so at least $Q/16$ points must have been removed.

There is one complication. At the start $V$ can be as large as a small power of $Q$, and it would take of order $(b/\kappa)\log Q$ rounds to bring it down at this rate. In so many rounds the lower bound for $V$ would also fall to a negative power of $Q$, and we could allow $S$ to miss only a still smaller fraction of the blocks. But the gain of our function is larger where $f$ is large: it satisfies $nf(n-1)\ge c_0\kappa f(n)^{1+s}$ for all $n\ge1$, with some $s$ of order $1/\kappa$ and a constant $c_0>0$. So a large potential falls faster, and in fact, if fewer than $Q/16$ points are removed in all, every round increases $V^{-s}$ by at least an amount of order $1/b$, whether $V$ is large or small. With this, a number of rounds of order $b$ is enough. We use this refinement to get the fraction of missed blocks in Theorem~\ref{thm:main}; for Theorem~\ref{thm:plane} alone one could do without it. The argument is carried out in Section~\ref{sec:ref}.

\subsection{Computing the scores from a sample}\label{sec:o-sample}

The process just described uses $S$ in two ways: to compute the scores and to choose the segments. The segments are cheap to describe, since it suffices to give the length of each, and the number of rounds is a small power of $Q$. The scores depend on all of $S$, and describing $S$ costs about $CQ\log Q$ bits, which is too much. We describe instead a random sample $\Sigma\subseteq S$ that contains each point of $S$ independently with probability $p$. With probability at least $3/4$ it has at most $4pCQ$ points, and then it costs $O_H(pCQ\log Q)$ bits. Since $C$ will have smaller order than $\log Q$, the choice $p=(\log Q)^{-2}$ makes this $o(Q)$. A block with $n$ points of $S$ contains $\Bin(n,p)$ sampled points, and we look for a function $Y$ with
\[
\E\,Y(\Bin(n,p))=f(n)\qquad\text{for all }n\ge0 .
\]
For fixed weights, averaging $w(F)\,Y(|(\Sigma\setminus\{x\})\cap F|)$ over the blocks $F$ through $x$ then gives an unbiased estimate of $v(x)$. It is accurate if $|Y|$ is at most a small power of $Q$, because the estimate ignores $x$ itself and, by (P), every other sampled point lies in at most a fraction $H/Q$ of the blocks through $x$.

This is where the factor $\log\log Q$ is lost. If $f(0)=1$ and $f$ has gain $\kappa\ge3$, then $f(n)\le n!/\kappa^n$. To reproduce such a rapid decrease from a sample of small density $p$, the function $Y$ must take values of size $p^{-\Omega(\kappa)}$; we prove this in Proposition~\ref{prop:degree}. Since the sample must cost only $o(Q)$ bits, $p$ is at most $1/\log Q$, and the condition $|Y|\le Q^{O(1)}$ forces
\[
\kappa=O\Bigl(\frac{\log Q}{\log(1/p)}\Bigr)=O\Bigl(\frac{\log Q}{\log\log Q}\Bigr),
\]
and we can handle sets of at most $CQ$ points only if $C$ is at most a constant times $\kappa$. In Section~\ref{sec:score} we construct a function $f$ whose gain has this order. All other steps of the proof lose only constant factors in $C$.

\subsection{Using one sample in every round}\label{sec:o-reuse}

There are too many rounds for a new sample in each of them. But if the lists are chosen with the help of $\Sigma$, then the later weights depend on $\Sigma$, and the estimates need no longer be unbiased. We avoid this difficulty by comparing two processes. The first one, the reference process of Section~\ref{sec:ref}, knows $S$ and uses the true scores. Its lists are random: the next point $x$ is chosen with probability proportional to $e^{\gamma v(x)}$, where $\gamma$ is a small power of $Q$, so that the points chosen have nearly the highest scores (the exponential mechanism). We do not simply take the points with the highest scores, because a small error in the scores could change such a list completely, whereas it changes these probabilities only slightly. This process does not use $\Sigma$, so if $\Sigma$ is chosen independently of it, then with high probability all estimates along its run are accurate. The second, the decoder of Section~\ref{sec:count}, uses the estimated scores instead. To compare the two, fix a run of the first process along which all estimates are accurate, and give the decoder the lengths of the segments of that run. As long as the decoder has made the same choices as in this run, both processes have the same weights and the same remaining points, so the next choice has almost the same probability in both. Over the whole run these probabilities change by a factor of at most $e^{o(Q)}$. Since there are only $e^{o(Q)}$ possible sequences of lengths, for a suitable sample and suitable lengths of the segments, the second process finds a set $W$ as above with probability at least $e^{-o(Q)}$.

This is enough by the argument in Section~\ref{sec:idea}, since the second process depends only on the message, which consists of the sample and the lengths.

\section{Preliminaries}\label{sec:setting}

\subsection{Notation}

In a block system as in Section~\ref{sec:systems}, $\E$ and $\Pr$ refer to a uniformly random block $F$, unless they concern $R$ or other random choices, which will be clear from the context. For $x\in X$ and a function $\chi(F)$ of a block, $\E_x\chi(F)=\frac1d\sum_{F\ni x}\chi(F)$ is the average over the $d$ blocks through $x$. Double counting gives, for every $U\subseteq X$ and every function $\chi(x,F)$ of a point and a block,
\begin{equation}\label{eq:dc}
\sum_{x\in U}\E_x\chi(x,F)=\frac1d\sum_{F}\sum_{x\in U\cap F}\chi(x,F)=Q\,\E\Bigl[\sum_{x\in U\cap F}\chi(x,F)\Bigr].
\end{equation}
In particular $\Pr[x\in F]=1/Q$ for every point $x$, and $\E|U\cap F|=|U|/Q$. By (P), ${\Pr[x,x'\in F]}\le H/Q^2$ for distinct points $x,x'$.

\subsection{Designs and planes}

\begin{lemma}\label{lem:design}
A $2$-$(v,k,\lambda)$ design with $\lambda\ge1$ and $2\le k<v$ is a block system in which every point lies in $d=\lambda(v-1)/(k-1)$ blocks and $Q=v/k$. It satisfies \textup{(P)} for every $H\ge1$. A projective plane of order $q\ge2$ satisfies \textup{(S)} and \textup{(P)} with $H=3$, $d=q+1$ and $Q=(q^2+q+1)/(q+1)\ge q$.
\end{lemma}

\begin{proof}
For a point $x$ that lies in $d_x$ blocks, counting the pairs $(y,F)$ with $y\ne x$ and $x,y\in F$ gives $\lambda(v-1)=d_x(k-1)$, so every point lies in $d=\lambda(v-1)/(k-1)$ blocks. Counting incident pairs then gives $Mk=vd$, so $Q=M/d=v/k$. Two distinct points lie in $\lambda=d(k-1)/(v-1)\le dk/v=d/Q$ common blocks, since $(k-1)/(v-1)\le k/v$ for $k\le v$; this gives (P).

A projective plane of order $q$ is a $2$-$(q^2+q+1,q+1,1)$ design, so $d=q+1$ and $Q=(q^2+q+1)/(q+1)=q+1/(q+1)$. Condition (S) with $H=3$ reads $q^2+q+1\le Q^3$, which holds since $Q^3\ge q^3\ge q^2+q+1$ for $q\ge2$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:design} from Theorem~\ref{thm:main}]
By Lemma~\ref{lem:design} the design satisfies (P), and (S) is the assumption $v\le(v/k)^H$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:plane} from Theorem~\ref{thm:main}]
By Lemma~\ref{lem:design}, Theorem~\ref{thm:main} applies with $H=3$ if $q$ is large, since $Q\ge q$. The function $t\mapsto t\log t/\log\log t$ is increasing for large $t$, so $c\,q\log q/\log\log q\le c\,Q\log Q/\log\log Q$. A set that meets every line misses no line, so the event in Theorem~\ref{thm:plane} is contained in the event in Theorem~\ref{thm:main}, whose probability is at most
\[
\exp\bigl(-(1-\rho)Q/300\bigr)\le\exp\bigl(-(1-\rho)q/300\bigr).\qedhere
\]
\end{proof}

\subsection{The upper bound}

\begin{proof}[Proof of Proposition~\ref{prop:upper}]
Let $g=\lceil\log(\theta(q+1)/\rho)/\theta\rceil$, which is at most $q+1$ for large $q$. Fix a point $x_0$ and lines $\ell_1,\dots,\ell_g$ through $x_0$, and let $T=\ell_1\cup\dots\cup\ell_g$, so $|T|=gq+1$.

We first count the lines that miss $T\cap R$. A line not through $x_0$ meets the $\ell_i$ in $g$ distinct points, so it misses $T\cap R$ with probability $(1-\rho)^g=e^{-\theta g}\le\rho/(\theta(q+1))$. There are $q^2$ such lines and $q+1$ lines through $x_0$, so the expected number of lines that miss $T\cap R$ is at most $\rho q/\theta+q+1$. By Markov's inequality, at most $\omega(q)q/4$ lines miss $T\cap R$ with probability $1-O_\rho(1/\omega(q))$.

Next, $\E|T\cap R|=\rho(gq+1)\le(\rho/\theta)\,q\log q+O_\rho(q)$ and $\Var|T\cap R|\le gq+1=O_\rho(q\log q)$, so by Chebyshev's inequality $|T\cap R|\le\E|T\cap R|+\omega(q)q/2$ with probability $1-o(1)$. Finally, every line meets $R$ with probability at least $1-N(1-\rho)^{q+1}$.

When all three events occur, we add to $T\cap R$ one point of $R$ on each line missing $T\cap R$. The resulting set meets every line and has size at most $(\rho/\theta)\,q\log q+O_\rho(q)+\frac34\omega(q)\,q$, which is at most $(\rho/\theta)\,q\log q+\omega(q)\,q$ for large $q$. The error probabilities depend only on $q$, $\rho$ and $\omega$, so one $q_0$ serves all planes.
\end{proof}

\section{The score}\label{sec:score}

We construct the function $f$ of Section~\ref{sec:o-score} together with its estimator. Recall that a positive function $f$ has gain $\kappa$ if $nf(n-1)\ge\kappa f(n)$ for all $n\ge1$. Let $D\ge1$ be an integer and $0<p<1$. We want a positive function $f$ with $f(0)=1$ and gain of order $D$ that can be estimated without bias from a sample of density $p$. If $f(n)$ is $(1-p)^n$ times a polynomial in $n$, then there is an unbiased estimator whose values can be bounded in terms of the degree of the polynomial and its size at the first few integers. So we look for a positive polynomial $\Phi$ of degree $O(D)$ with gain of order $D$.

The function $\prod_{i=1}^De^{-t/i}$, which is of order $D^{-t}$ for fixed $t$, has the required gain, but it is not a polynomial. We replace each factor by its Taylor polynomial of degree two, which, unlike the one of degree one, is positive. For $i\ge1$ let
\[
g_i(t)=1-\frac ti+\frac{t^2}{2i^2}=\frac{i^2+(i-t)^2}{2i^2}\ge\frac12,\qquad\Phi(t)=\prod_{i=1}^Dg_i(t),
\]
and let $f(n)=(1-p)^n\,\Phi(n)$ for integers $n\ge0$. Then $\Phi$ is a polynomial of degree $2D$, and
\begin{equation}\label{eq:flow}
f(0)=1,\qquad f(n)\ge(1-p)^n2^{-D}>0\quad\text{for all }n\ge0.
\end{equation}

By the next lemma, $f$ has gain $e^{-3}D$, and more where $n$ is large.

\begin{lemma}\label{lem:gain}
For every integer $n\ge1$ we have $n f(n-1)\ge e^{-3}\max(D,n)f(n)$.
\end{lemma}

\begin{proof}
Since $(1-p)^{n-1}\ge(1-p)^n$, it suffices to prove this for $\Phi$ in place of $f$. Let $A_i(t)=i^2+(i-t)^2=2i^2g_i(t)$, so $\Phi(n-1)/\Phi(n)=\prod_{i\le D}A_i(n-1)/A_i(n)$. We show that the factors with $i<n$ lose at most a constant in total and that those with $i\ge n$ contribute a factor of order $D/n$.

First let $1\le i\le n-1$, so $n\ge2$, and put $u=n-1-i$. Then $A_i(n)=A_i(n-1)+2u+1$, and $A_i(n-1)=i^2+u^2\ge(n-1)^2/2$ because $i+u=n-1$. Hence
\[
\sum_{i=1}^{n-1}\log\frac{A_i(n)}{A_i(n-1)}\le\frac2{(n-1)^2}\sum_{u=0}^{n-2}(2u+1)=2 .
\]
All terms on the left are positive. So the factors $A_i(n-1)/A_i(n)$ with $i\le\min(n-1,D)$ have product at least $e^{-2}$, also for $n=1$, when there are none.

Now let $n\le i\le D$. Then $A_i(n)=A_i(n-1)-(2(i-n)+1)$ and $A_i(n-1)\le2i^2$, so
\[
\log\frac{A_i(n-1)}{A_i(n)}\ge\frac{2(i-n)+1}{A_i(n-1)}\ge\frac1i-\frac{n-1/2}{i^2} .
\]
We have $\sum_{i=n}^D\frac1i\ge\log\frac Dn$, and $\sum_{i\ge n}\frac1{i^2}\le\sum_{i\ge n}\bigl(\frac1{i-1/2}-\frac1{i+1/2}\bigr)=\frac1{n-1/2}$. So if $n\le D$, the factors with $n\le i\le D$ have product at least $e^{-1}D/n$.

Together, $\Phi(n-1)/\Phi(n)\ge e^{-3}D/n$ if $n\le D$, and $\Phi(n-1)/\Phi(n)\ge e^{-2}$ if $n>D$.
\end{proof}

The following bound has two uses. It controls the estimator, and it shows that $f(n)$ can be large only if $n$ is large, so that the gain is larger there.

\begin{lemma}\label{lem:growth}
For every integer $n\ge0$ we have $f(n)^{1/(2D)}\le\Phi(n)^{1/(2D)}\le\frac eD\max(D,n)$.
\end{lemma}

\begin{proof}
For $1\le i\le D$, both $i$ and $|i-n|$ are at most $\max(D,n)$, so $g_i(n)\le\max(D,n)^2/i^2$. Hence $\Phi(n)\le\bigl(\max(D,n)^D/D!\bigr)^2$, and $D!\ge(D/e)^D$.
\end{proof}

The estimator comes from Newton's forward difference formula. Let $\Delta h(t)=h(t+1)-h(t)$, and define
\[
Y(j)=\Bigl(\frac{1-p}p\Bigr)^j\Delta^j\Phi(0)\qquad(j\ge0).
\]
Since $\Phi$ has degree $2D$, we have $Y(j)=0$ for $j>2D$.

\begin{lemma}\label{lem:estimator}
For every integer $n\ge0$ we have $\E\,Y(\Bin(n,p))=f(n)$. Moreover, $|Y(j)|\le(4e/p)^{2D}$ for all $j\ge0$, and hence $f(n)\le(4e/p)^{2D}$ for all $n\ge0$.
\end{lemma}

\begin{proof}
By Newton's formula,
\begin{align*}
\E\,Y(\Bin(n,p))&=\sum_{j=0}^n\binom nj p^j(1-p)^{n-j}\Bigl(\frac{1-p}p\Bigr)^j\Delta^j\Phi(0)\\
&=(1-p)^n\sum_{j=0}^n\binom nj\Delta^j\Phi(0)=(1-p)^n\Phi(n).
\end{align*}
For the bound let $j\le2D$. By Lemma~\ref{lem:growth}, $\Phi(i)\le(2e)^{2D}$ for $0\le i\le2D$. Hence $|\Delta^j\Phi(0)|\le\sum_{i\le j}\binom ji\Phi(i)\le2^j(2e)^{2D}$, and $((1-p)/p)^j2^j\le(2/p)^{2D}$. The bound on $f(n)$ follows from the first statement.
\end{proof}

\section{The reference process}\label{sec:ref}

This section analyzes a random process, the \emph{reference process}, that looks for points of a set $S$ with full knowledge of $S$. We show that if $S$ is small and misses few blocks, and the process always chooses points with nearly the highest scores, then it removes at least $Q/16$ points, fewer than an $\alpha$ fraction of them outside $S$ (Proposition~\ref{prop:ref}). Section~\ref{sec:count} imitates the process from a short message.

In this section and the next we fix $\rho\in(0,1)$, an integer $H\ge2$ and a block system that satisfies (S) and (P). We say that a statement holds \emph{for large $Q$} if it holds for $Q\ge Q_0$, where $Q_0$ depends only on $H$ and $\rho$. Put $L=\log Q$ and
\begin{equation}\label{eq:params}
D=\Bigl\lfloor\frac L{1000\log L}\Bigr\rfloor,\qquad p=L^{-2},\qquad\alpha=\frac{1-\rho}2,\qquad a=\frac{1-\rho}{160},\qquad C=\frac{aD}8,
\end{equation}
and let $f$ and $Y$ be the functions of Section~\ref{sec:score} for these values of $D$ and $p$. We will handle sets $S$ with at most $CQ$ points. We have $D,C\to\infty$ and $D/L\to0$ as $Q\to\infty$. Since $2D\log(4e/p)\le\frac L{500\log L}(2\log L+\log(4e))$, Lemma~\ref{lem:estimator} gives, for large $Q$,
\begin{equation}\label{eq:K}
|Y(j)|\le K\quad\text{and}\quad0<f(n)\le K\qquad\text{for all }j,n\ge0,\qquad\text{where }K=Q^{1/200}.
\end{equation}
The process has the following further parameters.
\begin{center}\vspace{2pt}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}ll@{}}
\toprule
$t=\lceil CQ+Q/16\rceil$ & length of a list \\
$b=Q^{1/10}$ & scale on which weights decrease \\
$m=\lceil2Db/C\rceil=\lceil16b/a\rceil$ & number of rounds \\
$\gamma=Q^{1/10}$ & strength of the preference for high scores \\
$\varepsilon=Q^{-1/20}$ & loss allowed in the choice of a listed point \\
\bottomrule
\end{tabular}\vspace{4pt}
\end{center}
The exact exponents are not important. The proof needs that $\gamma\varepsilon$, $b/K$ and $1/\varepsilon$ are positive powers of $Q$, and that $b\gamma$ is smaller than $Q^{1/3}$ by a positive power of $Q$; the error of the estimated scores will be at most $Q^{-1/3}$ (Lemma~\ref{lem:est}).

Let $S\subseteq X$. The reference process for $S$ is defined as follows.

A \emph{state} consists of a set $A\subseteq X$ of \emph{active} points and a weight $w(F)\in[0,1]$ for every block $F$. Initially $A=X$ and $w\equiv1$. The \emph{score} of a point $x\in X$ in a state is
\[
v(x)=\E_x\bigl[w(F)\,f(|(S\setminus\{x\})\cap F|)\bigr].
\]
The process has $m$ rounds. A round that starts in the state $(A,w)$ proceeds as follows.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item\label{r:list} \emph{List.} Choose a list $U=(u_1,\dots,u_r)$ of $r=\min(t,|A|)$ distinct active points, one after another. Each time, the next point $x$ is chosen among the active points not yet listed in this round, with probability proportional to $e^{\gamma v(x)}$, where $v$ is the score in the state $(A,w)$.
\item\label{r:cut} \emph{Cut.} Let $h$ be the largest integer in $\{1,\dots,r\}$ such that more than $(1-\alpha)h$ of the points $u_1,\dots,u_h$ lie in $S$, and let $h=0$ if there is none. We call $h$ the \emph{cut} of the round. Remove the points of $U_-=(u_1,\dots,u_h)$ from $A$.
\item\label{r:weights} \emph{Weights.} Replace $w(F)$ by
\[
w'(F)=w(F)\,\mathbf 1[U_-\cap F=\varnothing]\,e^{-k(F)/b},\qquad\text{where }k(F)=|U\cap F|.
\]
\end{enumerate}
We use the same letter for a list and for the set of its points. A block gets weight $0$ as soon as one of its points is removed, so
\begin{equation}\label{eq:inv}
\text{in every state, each block }F\text{ with }w(F)>0\text{ contains no removed point.}
\end{equation}
We call a list \emph{greedy} if each of its points had nearly the highest score when it was chosen, that is, if $v(u_j)\ge v(x)-\varepsilon$ whenever $x$ is an active point different from $u_1,\dots,u_{j-1}$.

\begin{proposition}\label{prop:ref}
Let $Q$ be large, and suppose that $|S|\le CQ$ and that $S$ misses at most $e^{-4D}M$ blocks. In every run of the reference process for $S$ in which all lists are greedy, at least $Q/16$ points are removed, and fewer than an $\alpha$ fraction of the removed points lie outside $S$.
\end{proposition}

The second statement follows from the first and step~\ref{r:cut}: each nonempty segment $U_-$ has fewer than $\alpha|U_-|$ points outside $S$, these segments are disjoint, and by the first statement at least one of them is nonempty.

To prove the first statement, for the rest of this section let $Q$ be large, let $S$ be a set with $|S|\le CQ$ that misses at most $e^{-4D}M$ blocks, and let \emph{the run} be a run of the reference process for $S$ in which all lists are greedy. We write $n=n(F)=|S\cap F|$ and follow the \emph{potential}
\[
V=\E\bigl[w(F)f(n(F))\bigr].
\]
Let $V_0$ be its initial value and $V_i$ its value after round $i$, and put $s=1/(2D)$. By Lemmas~\ref{lem:gain} and~\ref{lem:growth}, $nf(n-1)$ is at least of order $Df(n)^{1+s}$ for $n\ge1$, so the potential falls faster when it is large, as explained in Section~\ref{sec:o-weights}, and $V_i^{-s}$ is the natural quantity to follow. If fewer than $Q/16$ points are removed, then $V_i$ never falls below $e^{-3D}$, so that $V_i^{-s}\le e^{3/2}$, but $V_i^{-s}$ increases by at least $a/(3b)$ in every round. The number of rounds is chosen so that this is impossible.

We use that, for every list $U$ of the run,
\begin{equation}\label{eq:load}
\E|U\cap F|\le\frac tQ\le C+\frac18,\qquad
\E|U\cap F|^2\le\frac tQ+H\Bigl(\frac tQ\Bigr)^2=O_H(C^2)
\end{equation}
for large $Q$. The first bound holds since a random block contains a given point with probability $1/Q$. The second follows by counting ordered pairs of points of $U$, since by (P) a random block contains two given points with probability at most $H/Q^2$.

\begin{lemma}\label{lem:floor}
If fewer than $Q/16$ points are removed in the run, then for $0\le i\le m$ we have $V_i\ge e^{-3D}$.
\end{lemma}

\begin{proof}
Let $\mathcal G$ be the event that $F$ contains no point removed in the first $i$ rounds. Since fewer than $Q/16$ points are removed and $\Pr[x\in F]=1/Q$ for every point $x$, a union bound gives $\Pr[\mathcal G]\ge15/16$. Let $k_j(F)$ be the number of points of $F$ in the list of round $j$. On $\mathcal G$, the weight after round $i$ is $\exp(-\sum_{j\le i}k_j(F)/b)$, so \eqref{eq:flow} and Jensen's inequality give
\begin{align*}
V_i&\ge2^{-D}\,\E\Bigl[\mathbf 1_{\mathcal G}\exp\Bigl(-\sum_{j\le i}\frac{k_j}b-n\log\frac1{1-p}\Bigr)\Bigr]\\
&\ge\frac{15}{16}\,2^{-D}\exp\Bigl(-\E\Bigl[\sum_{j\le i}\frac{k_j}b+n\log\frac1{1-p}\Bigm|\mathcal G\Bigr]\Bigr).
\end{align*}
The conditional expectation of a nonnegative variable given $\mathcal G$ is at most $16/15$ times its expectation. By \eqref{eq:load} and the choice of $m$,
\[
\sum_{j\le i}\frac{\E k_j}b\le\frac mb\Bigl(C+\frac18\Bigr)\le\Bigl(\frac{2D}C+\frac1b\Bigr)\Bigl(C+\frac18\Bigr)=2D+\frac2a+o(1) ,
\]
and $\E n=|S|/Q\le C$, so $\E n\cdot\log\frac1{1-p}=O(pC)=o(1)$. Since $a$ depends only on $\rho$ and $\log2+\frac{16}{15}\cdot2<3$, the claim follows for large $Q$.
\end{proof}

The next lemma makes the comparison of Sections~\ref{sec:o-score} and~\ref{sec:o-weights} precise. Together with the gain of $f$, it shows that if the potential does not drop much in a round, then the average of $k(F)$ with weights proportional to $w(F)f(n(F))$ is many times larger than $C$, whereas by \eqref{eq:load} the unweighted average is at most about $C$.

\begin{lemma}\label{lem:compare}
Suppose that fewer than $Q/16$ points are removed in the run. Let $w$ and $w'$ be the weights before and after one of the rounds, and let $k(F)$ be the number of points of $F$ in the list of this round. Then
\[
\alpha\,\E\bigl[w'\,nf(n-1)\bigr]\le\E\bigl[w\,kf(n)\bigr]+\frac{2t\varepsilon}Q,
\]
where blocks with $n=0$ contribute $0$ to the left side.
\end{lemma}

\begin{proof}
We use the notation of the description above. Let $v$ be the scores at the start of the round, and let $A'=A\setminus U_-$ be the set of active points after it. Put $S'=S\cap A'$, let $U_+=(u_{h+1},\dots,u_r)$ be the rest of the list, and let $O=U_+\setminus S$. We compare the total scores of $S'$, $U_+$ and $O$.

\emph{$S'$ and $U_+$.} We have $|U_+|\ge|S'|$. Indeed, if $r=|A|$, then $U_+=A'$ as sets. Otherwise $r=t$, and $|U_+|=t-|U_-|\ge t-Q/16\ge CQ\ge|S'|$. So we can match the points of $S'\setminus U_+$ to distinct points of $U_+\setminus S'$. A point $x\in S'\setminus U_+$ was active and was never listed in this round, so its partner $u$ satisfies $v(x)\le v(u)+\varepsilon$ because the list is greedy. Since $v\ge0$, it follows that
\begin{equation}\label{eq:cmp1}
\sum_{x\in S'}v(x)\le\sum_{u\in U_+}v(u)+t\varepsilon .
\end{equation}

\emph{$U_+$ and $O$.} By the choice of $h$, at least $\alpha j$ of the first $j$ points of $U_+$ lie outside $S$, for every $j\le|U_+|$. Otherwise these points together with $U_-$ would form a longer initial segment with more than a $1-\alpha$ fraction of its points in $S$. Write $U_+=(x_1,\dots,x_l)$, let $\mu_j=\max_{j'\ge j}v(x_{j'})$ for $j\le l$ and $\mu_{l+1}=0$, and let $o_j=1$ if $x_j\notin S$ and $o_j=0$ otherwise. Then $\mu_1\ge\mu_2\ge\cdots$, and $\mu_j-\varepsilon\le v(x_j)\le\mu_j$ because the list is greedy. Summation by parts gives
\[
\sum_{j\le l}o_j\mu_j=\sum_{j\le l}(\mu_j-\mu_{j+1})\sum_{j'\le j}o_{j'}\ge\alpha\sum_{j\le l}(\mu_j-\mu_{j+1})\,j=\alpha\sum_{j\le l}\mu_j .
\]
The left side is at most $\sum_{x\in O}v(x)+t\varepsilon$, and the right side is at least $\alpha\sum_{u\in U_+}v(u)$. With \eqref{eq:cmp1} and $\alpha<1$ we obtain
\begin{equation}\label{eq:cmp2}
\alpha\sum_{x\in S'}v(x)\le\sum_{x\in O}v(x)+2t\varepsilon .
\end{equation}

\emph{In terms of blocks.} For $x\in O$ we have $x\notin S$, so $|(S\setminus\{x\})\cap F|=n(F)$, and \eqref{eq:dc} gives
\[
\sum_{x\in O}v(x)=Q\,\E\bigl[w\,|O\cap F|\,f(n)\bigr]\le Q\,\E[wkf(n)] .
\]
For $x\in S'$ and a block $F$ containing $x$ we have $|(S\setminus\{x\})\cap F|=n(F)-1$. If $w'(F)>0$, then $|S'\cap F|=n(F)$ by \eqref{eq:inv}. Since $w'\le w$, \eqref{eq:dc} gives
\[
\sum_{x\in S'}v(x)=Q\,\E\bigl[w\,|S'\cap F|\,f(n-1)\bigr]\ge Q\,\E\bigl[w'\,nf(n-1)\bigr],
\]
where blocks with $n=0$ contribute $0$. Inserting these two estimates into \eqref{eq:cmp2} and dividing by $Q$ gives the lemma.
\end{proof}

\begin{lemma}\label{lem:drop}
If fewer than $Q/16$ points are removed in the run, then for $1\le i\le m$ we have $V_i^{-s}\ge V_{i-1}^{-s}+a/(3b)$.
\end{lemma}

\begin{proof}
Let $w$, $w'$ and $k$ be as in Lemma~\ref{lem:compare} for round $i$, and let $V=V_{i-1}$ and $V'=V_i$. By Lemma~\ref{lem:growth} we have $\max(D,n)\ge\frac Def(n)^s$, so Lemma~\ref{lem:gain} gives $nf(n-1)\ge e^{-4}Df(n)^{1+s}$ for $n\ge1$. Moreover, $f(0)=1$, $0\le w'\le1$, and at most an $e^{-4D}$ fraction of the blocks have $n=0$. With Jensen's inequality we get
\[
\E\bigl[w'f(n)^{1+s}\mathbf 1[n\ge1]\bigr]\ge\E\bigl[(w'f(n))^{1+s}\bigr]-e^{-4D}\ge(V')^{1+s}-e^{-4D}.
\]
Since $\alpha e^{-4}=80e^{-4}a\ge\frac43a$, Lemma~\ref{lem:compare} now gives
\begin{equation}\label{eq:cmp3}
\tfrac43\,aD\bigl((V')^{1+s}-e^{-4D}\bigr)\le\E[wkf(n)]+\frac{2t\varepsilon}Q .
\end{equation}

Since $1-e^{-x}\ge x-x^2$ for $x\ge0$, we have $w-w'\ge w(1-e^{-k/b})\ge w(k/b-k^2/b^2)$ for every block, and hence $wk\le b(w-w')+k^2/b$. We multiply by $f(n)\in(0,K]$ and average. With \eqref{eq:cmp3} and \eqref{eq:load},
\[
\tfrac43\,aD(V')^{1+s}\le b(V-V')+\tfrac43\,aDe^{-4D}+\frac{K\,\E k^2}b+\frac{2t\varepsilon}Q .
\]
By Lemma~\ref{lem:floor}, $(V')^{1+s}\ge e^{-3D-3/2}$, and this is $Q^{-o(1)}$. Hence the term $\frac43aDe^{-4D}$ is of smaller order than $aD(V')^{1+s}$, and so are the last two terms, which are $O_H(C^2Q^{-1/20})$. So for large $Q$ the last three terms together are at most $\frac13aD(V')^{1+s}$, and we obtain $b(V-V')\ge aD(V')^{1+s}$, that is,
\[
V\ge(1+y)V'\qquad\text{with }y=\frac{aD}b(V')^s .
\]
Here $V'\le K$, so $(V')^s\le K^{1/(2D)}=L^{O(1)}$ and $y\le1/5$ for large $Q$. For $0\le y\le1/5$ and $0<s\le1$ the mean value theorem gives $1-(1+y)^{-s}\ge sy(1+y)^{-2}\ge\frac23sy$. Therefore
\[
(V')^{-s}-V^{-s}\ge(V')^{-s}\bigl(1-(1+y)^{-s}\bigr)\ge\frac23\,s\,y\,(V')^{-s}=\frac a{3b}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:ref}]
Suppose that fewer than $Q/16$ points are removed. By Lemma~\ref{lem:drop} and the choice of $m$ and $C$,
\[
V_m^{-s}\ge\frac{ma}{3b}\ge\frac{2aD}{3C}=\frac{16}3 .
\]
But $V_m^{-s}\le e^{3Ds}=e^{3/2}<5$ by Lemma~\ref{lem:floor}, a contradiction.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:count}

We now imitate the reference process without knowing $S$, using a short message instead. Let $n_0=\lfloor4pCQ\rfloor$. A \emph{message} consists of a set $\sigma\subseteq X$ with $|\sigma|\le n_0$ and integers $h_1,\dots,h_m\in\{0,\dots,t\}$. Given a message, the \emph{decoder} is the random process that differs from the reference process in two respects. In step~\ref{r:list} it uses, in place of the scores $v$, the estimated scores
\[
\hat v_\sigma(x)=\E_x\bigl[w(F)\,Y(|(\sigma\setminus\{x\})\cap F|)\bigr],
\]
and in step~\ref{r:cut} of round $i$ it uses the cut $\min(h_i,r)$. The \emph{output} of the decoder is the set $W$ of all points that it removes. The decoder uses neither $S$ nor $R$.

\begin{proposition}\label{prop:decode}
Let $Q$ be large. For every $S\subseteq X$ that satisfies $|S|\le CQ$ and misses at most $e^{-4D}M$ blocks, there is a message for which, with probability at least $\exp(-Q^{0.9})$, the output $W$ of the decoder satisfies
\begin{equation}\label{eq:W}
|W|\ge\frac Q{16}\qquad\text{and}\qquad|W\setminus S|<\alpha|W| .
\end{equation}
\end{proposition}

The message will consist of a typical random sample of $S$ and a likely sequence of cuts. First we show that such a sample estimates the scores well.

\begin{lemma}\label{lem:est}
Let $Q$ be large and let $|S|\le CQ$. Fix a weight function $w\colon\Lambda\to[0,1]$ and a point $x\in X$, and let $\Sigma\subseteq S$ contain each point of $S$ independently with probability $p$. Then
\[
\Pr_\Sigma\bigl[|\hat v_\Sigma(x)-v(x)|>Q^{-1/3}\bigr]\le\exp(-Q^{1/4}).
\]
\end{lemma}

\begin{proof}
For a block $F$ containing $x$, each point of $(S\setminus\{x\})\cap F$ belongs to $\Sigma$ independently with probability $p$, so $\E_\Sigma\hat v_\Sigma(x)=v(x)$ by Lemma~\ref{lem:estimator}. Changing whether a point $y\in S$ belongs to $\Sigma$ has no effect on $\hat v_\Sigma(x)$ if $y=x$. If $y\ne x$, it affects only the blocks that contain both $x$ and $y$. By (P) these are at most a fraction $H/Q$ of the blocks through $x$, so $\hat v_\Sigma(x)$ changes by at most $2HK/Q$. By McDiarmid's inequality \cite[Lemma~1.2]{McD89}, applied to the at most $CQ$ independent choices that determine $\Sigma$, the probability in question is at most
\[
2\exp\Bigl(-\frac{2\,Q^{-2/3}}{CQ\,(2HK/Q)^2}\Bigr)=2\exp\Bigl(-\frac{Q^{1/3-1/100}}{2H^2C}\Bigr)\le\exp(-Q^{1/4}).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:decode}]
Run the reference process for $S$, and independently choose a random set $\Sigma\subseteq S$ as in Lemma~\ref{lem:est}. Let $\mathbf u$ be the sequence of all lists of the run. Since $S$ is fixed, $\mathbf u$ determines all cuts, weights and scores of the run. We claim that with probability at least $1/2$ the following hold:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item all lists are greedy;
\item $|\hat v_\Sigma(x)-v(x)|\le Q^{-1/3}$ for every $x\in X$ in the state at the start of every round;
\item $|\Sigma|\le n_0$.
\end{enumerate}
For (i), a given point whose score is more than $\varepsilon$ below the highest available score is chosen with probability at most $e^{-\gamma\varepsilon}=\exp(-Q^{1/20})$. There are at most $mt\le Q^2$ choices and at most $|X|\le Q^H$ points, so (i) fails with probability $o(1)$. For (ii), condition on $\mathbf u$. The weights in every round are then fixed, and $\Sigma$ is still a random subset of $S$ with density $p$, because it is independent of $\mathbf u$. By Lemma~\ref{lem:est} and a union bound over the rounds and the points, (ii) fails with probability at most $mQ^H\exp(-Q^{1/4})=o(1)$. Finally, (iii) fails with probability less than $1/4$ by Markov's inequality, since $\E|\Sigma|\le pCQ$. This proves the claim.

Since $\Sigma$ is independent of $\mathbf u$ and (iii) restricts it to sets of size at most $n_0$, averaging over $\Sigma$ gives a fixed set $\sigma\subseteq S$ with $|\sigma|\le n_0$ such that, with probability at least $1/2$ over $\mathbf u$, (i) and (ii) hold for $\Sigma=\sigma$. There are at most $(t+1)^m$ possible sequences of cuts. So there is one, $(h_1,\dots,h_m)$, such that the set $\mathcal U$ of all $\mathbf u$ that have these cuts and satisfy (i) and (ii) with $\Sigma=\sigma$ has probability at least $\frac12(t+1)^{-m}$ in the reference process.

Consider the decoder with the message $(\sigma,h_1,\dots,h_m)$, and let $\mathbf u\in\mathcal U$. As long as the decoder has made the same choices as in $\mathbf u$, it is in the same state, because it uses the same cuts. For its next choice, the quantities $e^{\gamma\hat v_\sigma(x)}$ and $e^{\gamma v(x)}$ differ by a factor of at most $e^{\gamma Q^{-1/3}}$ in either direction, and so do their sums over the available points. So the decoder makes the same choice as $\mathbf u$ with at least $e^{-2\gamma Q^{-1/3}}$ times the probability in the reference process. Multiplying over the at most $mt$ choices and summing over $\mathbf u\in\mathcal U$, we see that the decoder produces a sequence in $\mathcal U$ with probability at least
\[
\frac12(t+1)^{-m}\exp\bigl(-2mt\gamma Q^{-1/3}\bigr)\ge\exp(-Q^{0.9})
\]
for large $Q$, since $m=O_\rho(Q^{1/10})$, $t=O(CQ)$ and $1+\frac2{10}-\frac13<0.9$. For each such sequence the output $W$ is the set of points removed by the reference process, so \eqref{eq:W} holds by Proposition~\ref{prop:ref}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $Q$ be large. We have $L/(2000\log L)\le D\le L/(1000\log L)$. The upper bound gives $e^{-4D}\ge Q^{-1/(250\log\log Q)}$, and the lower bound gives
\[
CQ=\frac{1-\rho}{1280}\,DQ\ge c\,\frac{Q\log Q}{\log\log Q}\qquad\text{with }c=\frac{1-\rho}{3\cdot10^6}.
\]
So it suffices to bound the probability that some $S\subseteq R$ with $|S|\le CQ$ misses at most $e^{-4D}M$ blocks. Suppose that there is such a set $S$. Since $W\setminus R\subseteq W\setminus S$ for every set $W$, Proposition~\ref{prop:decode} gives a message for which, with probability at least $\exp(-Q^{0.9})$ over the random choices of the decoder, the output satisfies
\begin{equation}\label{eq:WR}
|W|\ge\frac Q{16}\qquad\text{and}\qquad|W\setminus R|<\alpha|W| .
\end{equation}
Hence it suffices to bound the probability that $R$ has such a message.

Fix a message, and run the decoder independently of $R$. Given its output $W$ with $|W|\ge Q/16$, the number $|W\setminus R|$ has the distribution $\Bin(|W|,1-\rho)$, and $\alpha|W|$ is half its mean. By the Chernoff bound $\Pr[\Bin(k,\pi)\le\frac12k\pi]\le e^{-k\pi/8}$ \cite[Theorem~2.1]{JLR00}, the output satisfies \eqref{eq:WR} with probability at most $\exp(-(1-\rho)Q/128)$ over $R$ and the choices of the decoder. By Markov's inequality, the probability over $R$ that \eqref{eq:WR} has conditional probability at least $\exp(-Q^{0.9})$ given $R$ is at most $\exp(Q^{0.9}-(1-\rho)Q/128)$.

The number of messages is at most $(n_0+1)|X|^{n_0}(t+1)^m$. By (S), its logarithm is at most
\[
\log(n_0+1)+4pCQ\cdot HL+m\log(t+1)=O_H\Bigl(\frac Q{\log L}\Bigr)+O_\rho\bigl(Q^{1/10}L\bigr)=o(Q),
\]
since $p=L^{-2}$ and $C\le D\le L/\log L$. A union bound over the messages shows that $R$ has a message as above with probability at most $\exp(-(1-\rho)Q/300)$ for large $Q$.
\end{proof}

\section{Concluding remarks}\label{sec:limits}

\subsection{The factor \texorpdfstring{$\log\log q$}{log log q}}\label{sec:loss}

We return to the loss described in Section~\ref{sec:o-sample}. In our encoding the decoder receives the labels of about $p|S|$ sampled points, at a cost of order $\log Q$ bits each. For $|S|$ of order $Q\log Q$ the total is $o(Q)$ only if $p=o((\log Q)^{-2})$. (We could take $p=(\log Q)^{-2}$ because our sets are smaller.) The next proposition shows that for such $p$ the values of an unbiased estimator must be large if the gain is large.

\begin{proposition}\label{prop:degree}
Let $0<p<1$, $\kappa\ge3$ and $r=\lfloor\kappa/3\rfloor$. Let $Y\colon\mathbb Z_{\ge0}\to\mathbb R$ and $f(n)=\E\,Y(\Bin(n,p))$. Suppose that $f(0)=1$, and that $f(n)\ge0$ and $nf(n-1)\ge\kappa f(n)$ for $1\le n\le r$. Then
\[
\max_{0\le j\le r}|Y(j)|\ge\frac1{2(2p)^r}.
\]
\end{proposition}

\begin{proof}
Iterating the gain gives $0\le f(n)\le n!/\kappa^n$ for $n\le r$. Since $\binom rn n!\le r^n$ and $r/\kappa\le1/3$, it follows that
\[
|\Delta^rf(0)|\ge f(0)-\sum_{n=1}^r\binom rnf(n)\ge1-\sum_{n=1}^r\Bigl(\frac r\kappa\Bigr)^n\ge\frac12 .
\]
Adding one more Bernoulli trial shows that $\Delta f(n)=p\,\E[(\Delta Y)(\Bin(n,p))]$. Hence $\Delta^rf(0)=p^r\Delta^rY(0)$, and $|\Delta^rY(0)|\le2^r\max_{j\le r}|Y(j)|$.
\end{proof}

If $p\le(\log Q)^{-\delta}$ for a fixed $\delta>0$ and $|Y|$ is at most a fixed power of $Q$, then the proposition gives $\kappa=O(\log Q/\log\log Q)$, which is the order of the gain in Section~\ref{sec:score}; the constant depends on $\delta$ and on that power. Since our argument needs a gain of at least a constant times $C$ (Section~\ref{sec:o-score}), it cannot give a better order of magnitude with this encoding and with scores of this type. The proposition leaves at least two possibilities open. One is a score whose gain is needed only on average, over the values of $|S\cap F|$ that occur for a small set $S$ meeting every block. The other is a message that does not list the sampled points. For $C$ of order $\log Q$ the proposition forces $p$ to be at least a positive constant, so a message of $o(Q)$ bits would have to stand for a sample of order $Q\log Q$ points.

\subsection{Containers}\label{sec:containers}

A direct container argument for Theorem~\ref{thm:plane} would cover all sets that meet every line and have at most $\Gamma q$ points, for a fixed $\Gamma>1$, by a family of containers with at most $m_0=o(q^2)$ points each. It would then take a union bound over the containers $\mathcal C$ of the event that $R\cap\mathcal C$ contains such a set. This fails already because of the sets that contain a line. Fix a line $\ell$ and put $r=\lfloor\Gamma q\rfloor-(q+1)$. Every set $\ell\cup T$, where $T$ consists of $r$ points outside $\ell$, must lie in a container. There are $\binom{q^2}r$ such sets, and one container holds at most $\binom{m_0}r$ of them (and $m_0\ge r$, since a container holds such a set), so at least $(q^2/m_0)^r$ containers contain $\ell$. For each of them the event has probability at least $\Pr[\ell\subseteq R]=\rho^{q+1}$. Since $r$ has order $q$ and $q^2/m_0\to\infty$, the union bound tends to infinity.

Fix $\eta$ with $0<\eta<(1-\rho)/2$. Since $R$ contains at least $(1-\eta)(q+1)$ points of some line only with probability $e^{-\Omega_\rho(q)}$, one can exclude such sets $R$ in advance. But the same count, with $q^2$ replaced by $q^2+q+1-|B_0|$ and $r$ by $\lfloor\Gamma q\rfloor-|B_0|$, applies if $\ell$ is replaced by any fixed set $B_0$ that meets every line and has at most $(\Gamma-\delta)q$ points, where $\delta>0$ is fixed. The exclusion does not help if $R$, given that it contains $B_0$, is still unlikely to contain at least $(1-\eta)(q+1)$ points of any line. For example, let $q$ be odd, and let $B_0$ be the projective triangle in $\mathrm{PG}(2,q)$ \cite[Lemma~13.6]{Hir98}, which consists of the points $(0,1,-s)$, $(-s,0,1)$ and $(1,-s,0)$, where $s$ runs over the squares in $\mathbb F_q$, including $0$. It meets every line and has $3(q+1)/2$ points, at most $(q+3)/2$ of them on any line. If $R$ contains $B_0$, then it is still unlikely to contain $(1-\eta)(q+1)$ points of a line, since each line has at least $(q-1)/2$ points outside $B_0$ and the choice of $\eta$ leaves a margin of order $q$ above their expected number in $R$. Moreover, a uniformly random $T$ meets each line in a hypergeometric number of points with mean $O(1)$ for fixed $\Gamma$. By a tail bound and a union bound over the lines, almost all of the sets $B_0\cup T$ counted above therefore have at most $(q+3)/2+O(\log q)$ points on every line. So the count changes little if the containers only have to cover sets with fewer than $(1-\eta)(q+1)$ points on every line. Hence for $\Gamma>3/2$ the union bound tends to infinity in these planes even after the exclusion. We do not know whether a more refined container argument can succeed. The containers in \cite{N26} are only guaranteed to cover the sets with few points on every line, and a small blocking set need not be of this kind.

\subsection{The constant in the upper bound}\label{sec:constant}

The construction behind Proposition~\ref{prop:upper} starts from a set $T$ of candidate points that does not depend on $R$, and pays one further point for each line that misses $T\cap R$. The next proposition shows that no choice of $T$ makes the expected number of points counted in this way smaller than $(\rho/\theta)\,q\log q$.

\begin{proposition}\label{prop:oblivious}
For every projective plane of order $q$, every $\rho\in(0,1)$ and every $T\subseteq\cP$,
\[
\E\bigl[|T\cap R|+\#\{\ell\in\cL:\ell\cap T\cap R=\varnothing\}\bigr]>\frac\rho\theta\,q\log q,
\]
where $\theta=-\log(1-\rho)$.
\end{proposition}

\begin{proof}
Write $t=|T|$ and $t_\ell=|T\cap\ell|$. A line $\ell$ misses $T\cap R$ with probability $(1-\rho)^{t_\ell}=e^{-\theta t_\ell}$, and $\sum_\ell t_\ell=(q+1)t$. Since $u\mapsto e^{-\theta u}$ is convex, the expectation is at least
\[
h(t)=\rho t+N\exp\Bigl(-\frac{\theta(q+1)t}N\Bigr).
\]
Since $\theta>\rho$, the function $h$ on $[0,\infty)$ attains its minimum where $\exp(-\theta(q+1)t/N)=\rho/(\theta(q+1))<1$. The minimum is
\[
\frac{\rho N}{\theta(q+1)}\Bigl(1+\log\frac{\theta(q+1)}\rho\Bigr)>\frac\rho\theta\,q\,(1+\log q),
\]
since $N/(q+1)>q$ and $\theta(q+1)/\rho>q$.
\end{proof}

This is not a lower bound for $\beta(R)$, because a candidate set may depend on $R$ and because one added point can lie on several missed lines.

\subsection{Open problems}

Besides Alon's question whether $\beta(R)=\Theta(q\log q)$ for $\rho=1/2$ (Section~\ref{sec:results}), one may ask whether $\beta(R)=(\rho/\theta+o(1))\,q\log q$ with high probability. Section~\ref{sec:loss} names two ways around Proposition~\ref{prop:degree}, and Section~\ref{sec:containers} leaves open whether a more refined container argument can succeed.

\appendix

\section{The formalization}\label{app:lean}
\begingroup\emergencystretch=3em

Version 1.0 of the repository \url{\RepoURL} contains formal proofs in Lean~4 of every numbered result of this paper. They use Lean \texttt{4.37.1} and the version of Mathlib with the same tag. Projective planes are Mathlib's \texttt{Configuration.ProjectivePlane}, which is defined by the usual incidence axioms, and the distribution of $R$ is Mathlib's product Bernoulli measure \texttt{setBer}.

The file \texttt{Challenge.lean} imports only Mathlib and states, without proof, the numbered results outside Sections~\ref{sec:score} to~\ref{sec:count}, with the constants and failure probabilities of this paper. The file \texttt{Solution.lean} proves these statements from the library \texttt{RandomBlockingSets}, in which the proof of Theorem~\ref{thm:main} follows Sections~\ref{sec:score} to~\ref{sec:count} lemma by lemma and Theorem~\ref{thm:plane} is derived from it as in Section~\ref{sec:setting}. The two files were checked with Comparator (\texttt{lake comparator}), a tool included with Lean's build system that confirms that a proof proves the given statements. The proofs use only the standard axioms of Lean (\texttt{propext}, \texttt{Quot.sound} and \texttt{Classical.choice}). In the following table, the names on the left are in the namespace \texttt{RandomBlockingSets}, and those on the right, from the proof of Theorem~\ref{thm:main}, in \texttt{RandomBlockingSets.Proof}.
\begin{center}
\small
\begin{tabular}{@{}ll@{\hspace{3em}}ll@{}}
\toprule
Theorem~\ref{thm:plane} & \texttt{thm\_plane} & Lemma~\ref{lem:gain} & \texttt{lem\_gain}\\
Proposition~\ref{prop:upper} & \texttt{prop\_upper} & Lemma~\ref{lem:growth} & \texttt{lem\_growth}\\
Corollary~\ref{cor:nie} & \texttt{cor\_nie} & Lemma~\ref{lem:estimator} & \texttt{lem\_estimator}\\
Theorem~\ref{thm:main} & \texttt{thm\_main} & Proposition~\ref{prop:ref} & \texttt{prop\_ref}\\
Corollary~\ref{cor:design} & \texttt{cor\_design} & Lemma~\ref{lem:floor} & \texttt{lem\_floor}\\
Lemma~\ref{lem:design}, designs & \texttt{lem\_design} & Lemma~\ref{lem:compare} & \texttt{lem\_compare\_run}\\
Lemma~\ref{lem:design}, projective planes & \texttt{lem\_plane} & Lemma~\ref{lem:drop} & \texttt{lem\_drop}\\
Proposition~\ref{prop:degree} & \texttt{prop\_degree} & Proposition~\ref{prop:decode} & \texttt{prop\_decode}\\
Proposition~\ref{prop:oblivious} & \texttt{prop\_oblivious} & Lemma~\ref{lem:est} & \texttt{lem\_est}\\
\bottomrule
\end{tabular}
\end{center}
\medskip

The statements in \texttt{Challenge.lean} differ from the printed ones only in form, except that Theorem~\ref{thm:main} does not assume there that the set of points is nonempty, and that Corollary~\ref{cor:design} has its own $Q_0(H,\rho)$. For example, a probability of at least $1-\varepsilon$ is written as a bound on the probability of the complement, and the blocks of a design form a type, so repeated blocks are allowed. In the library, the assumption that $Q$ is large is a list of fifteen explicit conditions on $\rho$, $H$ and $Q$ (\texttt{Large}), which hold for $Q\ge Q_0(H,\rho)$ (\texttt{exists\_large}), and Proposition~\ref{prop:ref} is proved for every sequence of greedy lists, not only for runs of positive probability.

Theorem~\ref{thm:plane} is stated in \texttt{Challenge.lean} as follows. Here \texttt{I} is the unit interval, \texttt{P} and \texttt{L} are the sets of points and lines, and \texttt{ProjectivePlane.order P L} is the order~$q$.
\begin{lstlisting}
theorem thm_plane (ρ : I) (hρ0 : 0 < (ρ : ℝ)) (hρ1 : (ρ : ℝ) < 1) :
    ∃ q₀ : ℕ,
      ∀ (P L : Type) [Membership P L] [Fintype P] [Fintype L] [ProjectivePlane P L],
        q₀ ≤ ProjectivePlane.order P L →
        setBer((Set.univ : Set P), ρ)
            {R : Set P | ∃ B : Finset P, (↑B : Set P) ⊆ R ∧
              (∀ l : L, ∃ p ∈ B, p ∈ l) ∧
              (B.card : ℝ) < (1 - (ρ : ℝ)) / 3000000 * (ProjectivePlane.order P L : ℝ) *
                Real.log (ProjectivePlane.order P L) /
                Real.log (Real.log (ProjectivePlane.order P L))}
          ≤ ENNReal.ofReal
              (Real.exp (-(1 - (ρ : ℝ)) * (ProjectivePlane.order P L : ℝ) / 300))
\end{lstlisting}

\par\endgroup

\section*{How this paper was produced}

The author set out to have AI agents do original research in mathematics. He designed how the AI systems were set up and how they worked together, left the choice of problem and the direction of the research to Codex (OpenAI, model GPT-6.3 Astra), asked that the results be verified in Lean, and decided what to claim and publish.

Codex led the research and found the main argument and the proofs of Sections~\ref{sec:score} to~\ref{sec:count} and of Proposition~\ref{prop:degree}. A persistent research agent that the author had set up in ChatGPT (OpenAI) found the construction behind Proposition~\ref{prop:upper}. It had also used Newton's formula to estimate a polynomial from a sample, and this prompted the construction of the score. Claude (Anthropic, mainly Opus 5.5) wrote the text and the Lean formalization.

Every numbered result of this paper is proved in Lean; Appendix~\ref{app:lean} describes the formal proofs and how they were checked. The other statements of the paper, such as its remarks on other papers and on containers, and the search for earlier work have been checked only by AI systems. No mathematician has checked the proofs so far, and the author has read the paper but has not checked them. He is responsible for the paper, for the accuracy of this account, and for correcting any error that is found.

\begingroup
\small\raggedright

\endgroup

\end{document}